\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Symmetric octagons with vertex index above the hexagonal value},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\conv}{\operatorname{conv}}
\PaperTitle{Symmetric octagons with vertex index above the hexagonal value}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{31 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The vertex index of an origin-symmetric planar convex body minimizes the sum
of its vertex gauges over all finite enclosing polygons. The affine-regular
hexagon has value \(C=3+2\sqrt2\). We construct symmetric octagons
\[
K_\varepsilon=\conv\{\pm e_1,\pm e_2,
\pm(1-9\varepsilon,1-20\varepsilon),
\pm(-1+20\varepsilon,40\varepsilon)\}
\]
for which
\[
V(K_\varepsilon)=C+\frac{9\sqrt2-11}{2}\varepsilon+o(\varepsilon)
\qquad(\varepsilon\downarrow0).
\]
The same first-order expansion holds for the minimum cost of an
origin-centered enclosing quadrilateral. Thus the hexagonal value is not a
universal upper bound, even for symmetric octagons arbitrarily close to the
hexagon. The proof classifies all minimum hexagon enclosures and controls
their perturbations by retaining an exact nonnegative radial baseline.
No effective positive parameter cutoff is obtained.
\end{abstract}
\PaperAssuranceStatus{These are provisional candidate results. The written
proof and exact algebra checks have received adversarial AI correctness review
and a fresh-context exposition audit;
the proof uses earlier candidate results for the hexagon. No qualified human
mathematical examination or proof-assistant verification is documented.
The independent verification needed to treat the claims as established
remains incomplete.}

\section{Introduction}
The vertex index measures how economically a convex body can be enclosed by
a finite set of points, with each point charged its gauge in that body.
Bezdek and Litvak introduced this affine invariant and proved the planar
bounds \(4\le V(K)\le6\) for origin-symmetric convex bodies
\cite[Theorem~4.1(ii)]{BezdekLitvak}. Gluskin and Litvak subsequently
developed general-dimensional lower bounds and dimension-order upper bounds
for the index~\cite{GluskinLitvak2008,GluskinLitvak2012}.
An earlier calculation gives
\(V(H)=3+2\sqrt2\) for an affine-regular hexagon~\(H\), and gives the
lower bound~6 for every genuine five-vertex enclosure of~\(H\)
\cite[Theorem~1.1 and Section~5]{BarritzHexagon}. The value at~\(H\)
motivates the question whether it bounds the unrestricted vertex index of
every origin-symmetric planar convex body.

One possible approach is to restrict to centered quadrilaterals, whose index
we denote by~\(W\). An explicit octagon has \(W>3+2\sqrt2\)
\cite{BarritzOctagonW}. Since \(V\le W\), that result alone leaves the
unrestricted question open. Here we prove that octagons approaching~\(H\)
have an unrestricted index strictly larger than its value at~\(H\).
The new result concerns the proposed hexagonal threshold; it is not a
disproof of a published theorem asserting that threshold. The historical
hexagon assertion following Bezdek--Litvak's bound~6 was addressed in
\cite{BarritzHexagon}.

The central issue is that a minimum enclosure of~\(H\) need not be centered
or unique. A derivative calculation at one chosen enclosure cannot control
the derivative of the unrestricted minimum. We first identify the full
one-parameter family of minimum enclosures, including its endpoints and
symmetry images. Near that family, unequal gauge arguments and endpoint
crossings have a linear cost penalty. Their size is therefore \(O(\varepsilon)\)
for a perturbed minimum. The remaining radial motion can be as large as
\(O(\sqrt\varepsilon)\); its exact nonnegative cost is retained in a moving
reference polygon. A common primal--dual inequality then gives the positive
first-order lower bound, and an explicit centered enclosure gives the
matching upper bound.

The intended reader is familiar with planar polarity, convex gauges and
elementary compactness and asymptotic estimates. All new finite case
coverage and the uniform passage to the minimum are included below. The
earlier hexagon value and genuine-pentagon theorem are the named imported
mathematical inputs; their role and verification status are recorded in
Section~\ref{sec:assurance}.

\section{The family and the main theorem}
\label{sec:family}

For an origin-symmetric planar convex body $K$, write
\[
 N_K(x)=\inf\{t\geq0:x\in tK\}.
\]
The unrestricted vertex index and its centered-quadrilateral restriction are
\begin{align}
 V(K)&=\inf\left\{\sum_{i=1}^mN_K(p_i):
       K\subseteq\conv\{p_1,\ldots,p_m\},\ m\geq3\right\},
       \label{eq:V-definition}\\
 W(K)&=\inf\left\{2\bigl(N_K(u)+N_K(v)\bigr):
       K\subseteq\conv\{\pm u,\pm v\},\ \det(u,v)\neq0\right\}.
       \label{eq:W-definition}
\end{align}
All enclosing vertices in these definitions may be arbitrary real points.
Removing redundant nonzero points lowers the first objective without changing
the convex hull. Thus one may equivalently count only the actual extreme
vertices of an enclosing polygon. We call such a vertex list \emph{genuine}.
In particular,
\begin{equation}\label{eq:VleW}
 V(K)\leq W(K).
\end{equation}

We use the affine-regular hexagon
\[
 H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\},\qquad
 N_H(x,y)=\max\{|x|,|y|,|x-y|\},
\]
and the constants
\begin{equation}\label{eq:constants}
 C=3+2\sqrt2,\quad T=1+\sqrt2,\quad B=\frac T2,
 \quad A=1+\frac1{\sqrt2},\quad
 \kappa=\frac{9\sqrt2-11}{2}>0.
\end{equation}
For $0<\varepsilon\leq1/500$, put
\begin{equation}\label{eq:octagon-family}
 \begin{aligned}
 v_\varepsilon&=(1-9\varepsilon,1-20\varepsilon),\\
 w_\varepsilon&=(-1+20\varepsilon,40\varepsilon),\\
 K_\varepsilon&=\conv\{\pm e_1,\pm e_2,
                         \pm v_\varepsilon,\pm w_\varepsilon\}.
 \end{aligned}
\end{equation}
We abbreviate $N_{K_\varepsilon}$ to $N_\varepsilon$.

\begin{theorem}\label{thm:main}
For the origin-symmetric octagons in \eqref{eq:octagon-family},
\begin{align*}
 V(K_\varepsilon)&=C+\kappa\varepsilon+o(\varepsilon),\\
 W(K_\varepsilon)&=C+\kappa\varepsilon+o(\varepsilon)
 \qquad (\varepsilon\downarrow0).
\end{align*}
Consequently $V(K_\varepsilon)>C$ for every sufficiently small positive
$\varepsilon$.
\end{theorem}

The two displayed asymptotics do not assert exact equality of $V$ and $W$ at
a fixed positive parameter. Nor do we obtain an effective cutoff for
``sufficiently small.'' In particular, this argument does not determine whether
$V(K_{1/500})>C$. For every sufficiently small positive rational parameter,
however, \eqref{eq:octagon-family} is a rational octagon violating the proposed
bound $V\leq C$. The family converges to $H$, so the obstruction occurs
arbitrarily close to the affine-regular hexagon.

The lower bound rests on the complete equality classification in
Lemma~\ref{lem:equality} and the local growth estimate in
Lemma~\ref{lem:growth}. They permit the uniform perturbation argument below;
an explicit centered enclosure gives the matching upper coefficient.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=1.65]
\draw[gray,dashed] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
\draw[thick] (1,0)--(.982,.96)--(0,1)--(-.96,.08)--(-1,0)--(-.982,-.96)--(0,-1)--(.96,-.08)--cycle;
\foreach \p in {(1,0),(.982,.96),(0,1),(-.96,.08),(-1,0),(-.982,-.96),(0,-1),(.96,-.08)}\fill \p circle(1pt);
\node[right,xshift=2pt] at (1,0) {$e_1$};\node[above left] at (0,1) {$e_2$};
\node[above] at (.95,1.05) {$v_{1/500}$};
\node[above left] at (-1,.15) {$w_{1/500}$};
\begin{scope}[shift={(2.8,.03)},xscale=8,yscale=8]
\draw[gray,thin] (-.145,-.145) rectangle (.05,.205);
\draw[gray,dashed] (-.12,-.12)--(-.12,0)--(.02,.14);
\draw[thick] (-.11775,-.12)--(-.12,0)--(-.08,.08)--(.02,.1758333);
\fill (-.12,0) circle(.3pt);\fill (-.08,.08) circle(.3pt);
\node[right,font=\small,xshift=2pt] at (-.12,-.02) {$-e_1$};
\node[below right,font=\small,xshift=2pt,yshift=-2pt] at (-.08,.08) {$w_{1/500}$};
\end{scope}
\end{tikzpicture}
\caption{The geometry of $K_{1/500}$ (solid) and $H$ (dashed), with an
enlargement near $-e_1$ on the right. This parameter illustrates the family;
the theorem is asymptotic and supplies no unrestricted lower bound at this
particular parameter.}\label{fig:geometry}
\end{figure}

\begin{lemma}\label{lem:geometry}
Each $K_\varepsilon$ in \eqref{eq:octagon-family} has eight actual vertices.
Its polar has the cyclic vertices $n_0,n_1,n_2,n_3,-n_0,-n_1,-n_2,-n_3$, where
\begin{equation}\label{eq:polar}
 \begin{aligned}
 n_0&=\left(1,\frac{9\varepsilon}{1-20\varepsilon}\right),&
 n_1&=\left(\frac{20\varepsilon}{1-9\varepsilon},1\right),\\
 n_2&=\left(-\frac{1-40\varepsilon}{1-20\varepsilon},1\right),&
 n_3&=(-1,1/2).
 \end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{eq:body-comparison}
 (1-20\varepsilon)H\subset K_\varepsilon
                     \subset(1+20\varepsilon)H,
\end{equation}
and hence
\begin{equation}\label{eq:gauge-comparison}
 \frac{N_H(x)}{1+20\varepsilon}\leq N_\varepsilon(x)
            \leq\frac{N_H(x)}{1-20\varepsilon}.
\end{equation}
\end{lemma}

\begin{proof}
In the cyclic order $e_1,v_\varepsilon,e_2,w_\varepsilon,
-e_1,-v_\varepsilon,-e_2,-w_\varepsilon$, the successive turn determinants,
starting at $v_\varepsilon$, are
\[
 1-29\varepsilon,\quad 1-29\varepsilon-40\varepsilon^2,
 \quad20\varepsilon,\quad20\varepsilon-40\varepsilon^2,
\]
repeated by symmetry. They are positive on the stated interval. Inverting
the supporting-line equations for consecutive vertices gives
\eqref{eq:polar}; testing the other generators confirms the inequalities.
Thus $N_\varepsilon(x)=\max_{0\leq i\leq3}|n_i\cdot x|$.

For the upper inclusion in \eqref{eq:body-comparison}, the four generators in
\eqref{eq:octagon-family} have $H$-gauge at most $1+20\varepsilon$.
For the lower inclusion, the scaled axis generators lie in $K_\varepsilon$
by convexity. At $(1-20\varepsilon)(1,1)$ the four polar forms have values
\[
 1-11\varepsilon,\quad
 \frac{(1-20\varepsilon)(1+11\varepsilon)}{1-9\varepsilon},
 \quad20\varepsilon,\quad-\frac{1-20\varepsilon}{2}.
\]
Their absolute values are at most $1$; for the second expression,
\[
 1-\frac{(1-20\varepsilon)(1+11\varepsilon)}{1-9\varepsilon}
 =\frac{220\varepsilon^2}{1-9\varepsilon}\geq0.
\]
Symmetry gives the remaining scaled generators. The gauge comparison follows
from the inclusions.
\end{proof}

\section{All minimum enclosures of the hexagon}
\label{sec:equality}

We use the earlier results $V(H)=C$ and the lower bound $6$ for every genuine
five-vertex enclosure of $H$ from \cite{BarritzHexagon}. The complete equality
classification needed here is proved below. It is stronger than exhibiting
a family of noncentral minimum enclosures.

Put $k=1/\sqrt2$ and let
\begin{equation}\label{eq:rotation}
 R=\begin{pmatrix}1&-1\\1&0\end{pmatrix}.
\end{equation}
This linear map preserves $H$ and satisfies $R^3=-I$.

\begin{lemma}[Complete hexagon equality set]\label{lem:equality}
Every enclosing polygon of $H$ with actual-vertex cost $C$ is a quadrilateral.
Up to a linear symmetry of $H$ and cyclic vertex labels, its vertices are
\begin{equation}\label{eq:equality-vertices}
 p=(A,kS),\quad q=(0,Q),\quad r=(-A,-kQ),\quad s=(0,-S),
 \qquad Q+S=T,\quad 1\leq Q,S\leq\sqrt2.
\end{equation}
Conversely, these quadrilaterals enclose $H$ and have cost $C$.
The three orientations $R^j$, $j=0,1,2$, of this family suffice.
\end{lemma}

We give the contact calculation, including the equality conditions in the
reductions. An actual vertex of an enclosure has gauge at least $1$.
Triangles and genuine pentagons enclosing $H$ cost at least $6$, as do
polygons with at least six vertices. Thus a cost-$C$ actual hull is a genuine
quadrilateral. Every side supports $H$: a slack side permits one of its
endpoints to slide toward a contact on the other incident side, or radially
inward if both sides are slack, strictly lowering its gauge. A fuller version
of this general argument is given in Lemma~\ref{lem:localization} below.

\subsection{Contact gaps and their kernels}

The cyclic vertices of $H^\circ$ are
\[
 \ell_0=(1,0),\ \ell_1=(0,1),\ \ell_2=(-1,1),\
 \ell_3=(-1,0),\ \ell_4=(0,-1),\ \ell_5=(1,-1).
\]
Parameterize its closed edge $j$ by
$a_j(t)=(1-t)\ell_j+t\ell_{j+1}$, with indices modulo $6$.
First take normals in edge interiors. Lift their cyclic edge labels to
$J_1\leq\cdots\leq J_4$ and set $J_5=J_1+6$. Their gaps
$d_i=J_{i+1}-J_i$ sum to $6$ and belong to $\{0,1,2,3\}$.
A gap at least $4$ would force an angular gap at least $\pi$, inconsistent
with a bounded enclosure. For gap $0$ the parameters increase; for gap $3$
the first parameter exceeds the second.

If consecutive normals are $a_j(t)$ and $a_{j+d}(s)$, write $u=1-t$, $v=s$.
The gauge of their intersection is
\begin{equation}\label{eq:kernels}
 \begin{array}{c|c|c}
 d&\text{cost}&\text{parameter condition}\\ \hline
 0&1&t<s\\[5pt]
 1&f(u,v)=\dfrac{u+v}{u+v-uv}&0\leq u,v\leq1\\[8pt]
 2&g(u,v)=\dfrac{1+\max(u,v)}{1-uv}&0\leq u,v\leq1,\ (u,v)\ne(1,1)\\[8pt]
 3&h(u,v)=\dfrac2{1-u-v}&u+v<1.
 \end{array}
\end{equation}
For example, starting at $j=0$, the four intersection formulas in terms of
$t,s$ are
\[
 (1,1),\quad
 \frac{(1-t,1-t+s)}{1-t+ts},\quad
 \frac{(1-t-s,2-t)}{1-s+ts},\quad
 \frac{(-t-s,2-t-s)}{t-s}.
\]
In the second formula the second coordinate gives the gauge; in the third,
the second coordinate and the coordinate difference compete; in the fourth,
the coordinate difference dominates. This gives \eqref{eq:kernels}.

The polygon cost is the cyclic sum of the four kernels. Set $f(0,0)=1$,
the continuous \emph{cost} limit, since $f(u,v)-1=uv/(u+v-uv)\to0$.
No unique intersection-point limit is asserted at that parameter pair.
We retain one kernel term for every indexed pair when taking limits. We call
this the \emph{counted cost}; coincident limiting intersections do not erase
one of its terms. This convention is needed only in endpoint reductions.
For the actual equality polygons all four vertices and normals are distinct.
On this closed parameter domain the counted cost is at least $C$: it is a
limit of costs of genuine supporting quadrilaterals, each of which is at
least $V(H)=C$.

The endpoint identities are
\begin{align*}
 f(u,0)&=f(0,u)=1,& f(1,v)&=g(0,v)=1+v,\\
 f(u,1)&=g(u,0)=1+u,&
 g(1,v)&=h(0,v)=\frac2{1-v},\\
 &&g(u,1)&=h(u,0)=\frac2{1-u}.
\end{align*}
Every genuine endpoint configuration is covered by these limits: perturb a
normal at a polar vertex into either incident edge. Positive successive
determinants and strict nonincident vertex-side inequalities persist for
small perturbations, and the quadrilateral converges to the original one.

There are $\binom93-4\binom53=44$ ordered gap words: count nonnegative
four-tuples of sum $6$, then exclude an entry at least $4$. Two such entries
cannot occur simultaneously. Rotation and reversal give exactly the nine
types in Table~\ref{tab:gaps}; the orbit sizes sum to $44$.
\begin{table}[t]
\centering
\small
\begin{tabular}{ccl}
\hline
Representative&Orbit size&Lower-bound or equality case\\ \hline
$(0,0,3,3)$&4&At least $10$\\
$(0,1,2,3)$&8&At least $6$\\
$(0,1,3,2)$&8&At least $6$\\
$(0,2,1,3)$&8&At least $6$\\
$(0,2,2,2)$&4&Repeated-contact endpoints\\
$(0,3,0,3)$&2&At least $6$\\
$(1,1,1,3)$&4&Adjacent-unit reduction, then at least $6$\\
$(1,1,2,2)$&4&Adjacent-double-gap case\\
$(1,2,1,2)$&2&Alternating equality family\\ \hline
\end{tabular}
\caption{The complete quadrilateral contact-gap catalog. Endpoint
calculations retain counted costs before identifying genuine polygons.}
\label{tab:gaps}
\end{table}

\subsection{Three reductions and the excluded types}

The functions $f,g,h$ are symmetric and nondecreasing in each argument on
their finite domains. Three elementary reductions suffice.

First, $f$ is separately concave:
\[
 f_{uu}(u,v)=-\frac{2v^2(1-v)}{(u+v-uv)^3}\leq0.
\]
If a normal has unit gaps on both sides, its two incident costs are concave
in its parameter. Moving it to an endpoint does not increase the sum and
changes the adjacent gap pair $(1,1)$ to $(0,2)$ or $(2,0)$ after relabeling.

Second, at a repeated contact the internal kernels equal $1$. Move the first
parameter to $0$ and the last to $1$. The external arguments decrease, so
the total counted cost does not increase. All internal unit terms remain.

Third, if $v\leq u$ and $c\in[0,1]$, the affected sum when a larger argument
of $g$ is lowered is
\begin{equation}\label{eq:equalization-derivative}
 \Phi(u)=g(u,v)+f(c,1-u),\qquad
 \Phi'(u)=\frac{1+v}{(1-uv)^2}
             -\frac{c^2}{[1-(1-c)u]^2}\geq v.
\end{equation}
Indeed the first term is at least $1+v$ and the second at most $1$ when
$c>0$. If $c=0$, the $f$ term is constant. Continuity handles the finite
endpoints. Thus the larger argument can be decreased to the smaller one.

The types with a gap $3$ cannot give cost $C$. After the repeated-contact
reduction, the three placements of positive gaps $(3,2,1)$ have costs
\[
 2+t+f(1-t,s)+\frac2s,\qquad
 2+g(1-t,s)+\frac2s,\qquad
 4-s+\frac2{t-s},
\]
respectively. The first decreases in $s$ to its value $6$ at $s=1$:
with $u=1-t$,
\[
 \frac{\partial}{\partial s}\left(f(u,s)+\frac2s\right)
 =\frac{u^2}{(u+s-us)^2}-\frac2{s^2}\leq-\frac1{s^2}.
\]
The second is at least $3+s+2/s\geq6$. The third is at least
$4-s+2/(1-s)\geq6$, because its excess over $6$ is $s(1+s)/(1-s)$.
For positive gaps $(3,3)$, two doubled contacts give $2+2+2=6$;
a tripled contact gives $2+2/t+2/(1-t)\geq10$.
The type $(1,1,1,3)$ reduces by concavity to one of these cases.

\subsection{Equality in the three remaining types}

For $(0,2,2,2)$ take edge labels $0,0,2,4$, with parameters $a<b$ on
edge $0$ and $c,d$ on edges $2,4$, respectively.
The cost is
\[
 1+g(1-b,c)+g(1-c,d)+g(1-d,a).
\]
The function $g$ is strictly increasing in each argument throughout its finite
domain: for a positive other argument the denominator strictly decreases,
and with the other argument zero, $g(u,0)=1+u$. Equality in the repeated-contact
reduction therefore forces $a=0,b=1$. The remaining expression is
\[
 5-u-v+g(u,v),\qquad u=1-c,\quad v=d.
\]
For $u\geq v>0$, its derivative in $u$ is
$-1+(1+v)/(1-uv)^2>0$; the edge $v=0$ has cost $6$.
Equality at $C$ consequently requires $u=v=x$. Writing $y=1-x$ gives
\[
 5-2x+\frac1{1-x}=3+2y+\frac1y\geq C,
\]
with equality only at $y=k$. Hence $c=k,d=1-k$.
The corresponding normals are
$(1,0),(0,1),(-1,1-k),(1-k,-1)$.
The symmetry $R$ acts on normals by $(u,v)\mapsto(-v,u+v)$ and sends these
to an alternating-family endpoint with $Q=1,S=\sqrt2$.

For the adjacent type $(2,2,1,1)$ take edge labels $0,2,4,5$.
Its cost is
\[
 g(1-a,b)+g(1-b,c)+f(1-c,d)+f(1-d,a).
\]
If an interior $d$ attains the global minimum $C$, the last two terms,
being concave, must have constant sum. Their second derivatives force
$a,c\in\{0,1\}$. The four resulting costs are
\[
\begin{array}{c|l}
(a,c)&\text{cost}\\ \hline
(0,0)&2/(1-b)+4-b+d\geq6,\\
(0,1)&2+2/(1-b)+2/b\geq10,\\
(1,0)&6,\\
(1,1)&4+b+2/b-d\geq6.
\end{array}
\]
Thus $d$ is an endpoint. Relabeling that normal gives the preceding repeated
contact, hence an equality-family endpoint. A relabeling that coincides with
another normal does not describe the given genuine quadrilateral.

Finally, the alternating labels $0,2,3,5$ have cost
\begin{equation}\label{eq:alternating-cost}
 F_0=g(1-a,b)+f(1-b,c)+g(1-c,d)+f(1-d,a).
\end{equation}
Equality in a nontrivial downward equalization can occur only if the smaller
argument is $0$ and the adjacent $f$ parameter in
\eqref{eq:equalization-derivative} is $1$. Otherwise that derivative is
strictly positive on an interval. For the first $g$ this exceptional flat
case requires either $b=d=0$ or $a=c=1$. Substitution gives total cost $6$
in either case. The same argument applies to the other $g$. Thus at cost $C$
the parameters already satisfy
\[
 1-a=b=x,\qquad1-c=d=y.
\]
Put $Q=(1-x)^{-1}$, $S=(1-y)^{-1}$ and $z=Q+S$. The cost becomes
\begin{equation}\label{eq:G}
 G(z)=z+\frac{2z}{z-1},\qquad
 G(z)-C=\frac{(z-T)^2}{z-1}.
\end{equation}
It equals $C$ precisely when $z=T$; since $Q,S\geq1$, this means
$1\leq Q,S\leq\sqrt2$. Direct inversion gives the cyclic vertices
$(0,Q),(-A,-kQ),(0,-S),(A,kS)$, proving
\eqref{eq:equality-vertices}.
The linear reflection $(x,y)\mapsto(x,x-y)$ exchanges $Q,S$ in this family.
Its other symmetry images are obtained by $R$; since $R^3=-I$ also exchanges
$Q,S$ at the level of the whole polygon, the three stated orientations suffice.
This proves Lemma~\ref{lem:equality}.

\section{Linear growth away from the radial family}
\label{sec:growth}

The classification alone does not justify differentiating the minimum.
We next obtain the quantitative separation needed to control perturbed
minimizers. An auxiliary radial family extends
\eqref{eq:equality-vertices} by allowing $Q+S=z$ to vary near $T$:
\begin{equation}\label{eq:radial-family}
 \begin{gathered}
 A_z=\frac z{z-1},\quad k_z=\frac1{z-1},\quad
 \rho_z=\frac{z-1}{z},\quad\sigma_z=\frac1z,\\
 p_z=(A_z,k_zS),\quad q_z=(0,Q),\quad
 r_z=(-A_z,-k_zQ),\quad s_z=(0,-S),\qquad Q,S\geq1.
 \end{gathered}
\end{equation}
Its four normalized support normals are
\begin{equation}\label{eq:radial-normals}
 \left(\frac{Q-1}{Q},\frac1Q\right),\quad
 \left(-1,\frac1Q\right),\quad
 \left(-\frac{S-1}{S},-\frac1S\right),\quad
 \left(1,-\frac1S\right).
\end{equation}
They belong to $\partial H^\circ$, so the radial polygon encloses $H$.
Its vertex gauges are $A_z,Q,A_z,S$, giving exact cost $G(z)$.

\begin{lemma}[Growth and radial projection]\label{lem:growth}
In a neighborhood of the complete compact set of $H$-optimal supporting
quadrilaterals, there are finitely many normal charts with the following
property. Each chart has a nonnegative defect $\eta$ and a projection to a
symmetry image of \eqref{eq:radial-family} such that
\begin{equation}\label{eq:weak-growth}
 F_0\geq G(z)+c\eta
       =C+\frac{(z-T)^2}{z-1}+c\eta
\end{equation}
for one $c>0$. The projection changes normal parameters, normals, and
intersection vertices by $O(\eta)$, uniformly locally.
\end{lemma}

\begin{proof}
In the canonical alternating chart \eqref{eq:alternating-cost}, lower the
larger argument of each $g$ to the smaller. Define
\[
 x=\min(1-a,b),\quad y=\min(1-c,d),\quad
 Q=(1-x)^{-1},\quad S=(1-y)^{-1}.
\]
The resulting equalized configuration is \eqref{eq:radial-family}.
At an equality point, the derivative in
\eqref{eq:equalization-derivative} for the first equalization simplifies to
\begin{equation}\label{eq:DQ}
 D_Q=\frac{Q^3}{2Q-1}-\frac{Q^2}{2}
     =\frac{Q^2}{2(2Q-1)}\geq\frac12,
 \qquad1\leq Q\leq\sqrt2.
\end{equation}
Indeed the smaller argument is $x=1-1/Q$, and the adjacent parameter is
$1/S$. The second denominator in \eqref{eq:equalization-derivative} equals
$(Q+S-1)/(QS)$, so the identity follows from $Q+S=T$.
The last inequality is equivalent to $(Q-1)^2\geq0$.
The second equalization gives the same formula with $S$.
These are one-sided derivatives on the designated larger-argument branches.
They extend continuously to equality, including both independent endpoints.
Consequently they have a common positive lower bound in a sufficiently small
neighborhood of the compact family. Integrating the two successive reductions
gives a linear penalty for
$|1-a-b|+|1-c-d|$. The first reduction keeps the second path in that neighborhood.

At $Q=1$, the canonical parameters are $(a,b,c,d)=(1,0,k,1-k)$.
Exactly the first two normals are at polar vertices. Each can use either
incident edge, giving four charts. The chart with neither crossing is
\eqref{eq:alternating-cost}. The other three costs are
\begin{align}
 F_{10}&=f(1-t,b)+f(1-b,c)+g(1-c,d)+g(1-d,t),\nonumber\\
 F_{01}&=f(1-a,1-\tau)+g(\tau,c)+g(1-c,d)+f(1-d,a),
              \label{eq:endpoint-charts}\\
 F_{11}&=1+g(\tau,c)+g(1-c,d)+g(1-d,t).\nonumber
\end{align}
Here $t,\tau\geq0$ measure crossing into the common intervening edge.
The two crossing partials in the mixed charts are
\begin{align*}
 \partial_tF_{10}
 &=-\frac{b^2}{(1-t+bt)^2}
       +\frac{(1-d)(2-d)}{[1-(1-d)t]^2},\\
 \partial_\tau F_{01}
 &=-\frac{(1-a)^2}{(1-a\tau)^2}
       +\frac{c(1+c)}{(1-c\tau)^2}.
\end{align*}
At the endpoint each equals $k(1+k)=B>0$. The relevant $g$ branches are fixed
and their denominators nonsingular nearby. Thus the derivatives remain
positive while \emph{all} the other parameters vary nearby. In the
both-crossing chart the exterior $g$ terms give the same positive partials;
the internal intersection has cost $1$. Its two normals remain distinct near
the opposite endpoints of their common polar edge. Resetting crossings to
zero therefore does not merge them.

Decrease the crossing parameters to zero and relabel into the closed
alternating chart. If its resulting parameters are $a',b',c',d'$, define
\begin{equation}\label{eq:eta}
 \eta=(\text{sum of crossing parameters present})
       +|1-a'-b'|+|1-c'-d'|.
\end{equation}
The crossing-parameter sum is zero in the canonical chart. Integrating the crossing partials and
then the two equalizations proves \eqref{eq:weak-growth}. The normal-parameter
distance to the projection is bounded by a constant times $\eta$.
The endpoint $S=1$ follows by exchanging $Q,S$; symmetry gives all orientations.

For completeness, put $x=1-1/Q$, $y=1-1/S$ on the equality family.
Its consecutive canonical normals are
\[
 (x,1-x),\quad(-1,1-x),\quad(-y,-1+y),\quad(1,-1+y).
\]
Their consecutive determinants are
\begin{equation}\label{eq:family-determinants}
 1-x^2,\quad1-xy,\quad1-y^2,\quad1-xy,
 \qquad\text{each at least }\sqrt2-\frac12>0.
\end{equation}
Hence intersection formulas have uniformly bounded derivatives nearby.
This turns the parameter-distance estimate into the asserted vertex estimate.
The limiting extra polar points $\pm n_3$ subdivide old polar edges at their
midpoints. Across all equality symmetries the side-normal edge parameters
belong to $[0,1-k]\cup[k,1]$, separated from $1/2$ by $k-1/2>0$.
These subdivisions create no further local normal chart. This separation
concerns \emph{side normals}; the same $n_3$ will be essential as a gauge
lower covector at a primal vertex.
\end{proof}

\section{Localization of unrestricted minimizers}
\label{sec:localization}

\begin{lemma}\label{lem:localization}
For all sufficiently small positive $\varepsilon$, the unrestricted minimum
for $K_\varepsilon$ is attained by a genuine quadrilateral supporting the body
on every side. Every sequence of these minimizing quadrilaterals has, after
cyclic labeling and a subsequence, a limit in
Lemma~\ref{lem:equality}.
\end{lemma}

\begin{proof}
Every actual vertex of an enclosure has gauge at least $1$. Six or more
actual vertices therefore cost at least $6$. For a triangle, let
$0=\sum_{i=1}^3\alpha_i p_i$, with $\alpha_i>0$ and $\sum\alpha_i=1$.
Symmetry and containment imply
\[
 N_K(p_i)=N_K(-p_i)\geq N_P(-p_i)
                   =\frac{1-\alpha_i}{\alpha_i}.
\]
Summing gives at least $6$.

Put $\alpha=1-20\varepsilon$, $\beta=1+20\varepsilon$.
Scaling an optimal $H$ quadrilateral by $\beta$ gives a feasible enclosure of
$K_\varepsilon$ with cost at most $C\beta/\alpha$.
If a genuine pentagon encloses $K_\varepsilon$, scaling it by $1/\alpha$
preserves genuineness and gives an enclosure of $H$. The imported pentagon
bound and \eqref{eq:gauge-comparison} give cost at least $6\alpha/\beta$.
The latter exceeds the quadrilateral upper bound whenever
\begin{equation}\label{eq:pentagon-threshold}
 0<\varepsilon<
 \frac{\sqrt6-\sqrt C}{20(\sqrt6+\sqrt C)}.
\end{equation}
The threshold in \eqref{eq:pentagon-threshold} is approximately
$3.63\times10^{-4}$, which is below $1/500$. In this range the feasible
quadrilateral upper bound is also less than $6$.

Attainment follows by using five point slots, filling unused slots by $0$,
inside a fixed gauge-cost sublevel below $6$. The slots lie in a compact set;
convex-hull containment is closed. The objective attains its minimum, and
discarding unused or nonextreme slots leaves a genuine polygon. The preceding
bounds force exactly four actual vertices.

Every side supports the body. If a side is slack, choose an endpoint $p$.
When both incident sides are slack, a small movement toward $0$ preserves
containment and lowers its gauge. Otherwise the other side supports $K$ at
a point $q$. Move $p$ slightly toward $q$ on that line. The changed slack
inequality and strict vertex angles persist, whereas
$N_K((1-t)p+tq)<N_K(p)$ because $N_K(q)\leq1<N_K(p)$.
The last strict inequality holds since an endpoint in $K$ would itself
meet the allegedly slack side. This is a single-vertex motion, not a claim
about translating an entire side.

The body comparison also gives
$C\alpha/\beta\leq V(K_\varepsilon)\leq C\beta/\alpha$, hence convergence to
$C$. Minimizing vertices stay bounded. A subsequential limit encloses $H$
and has total $H$-gauge $C$. Every limiting slot has gauge at least $1$.
If one ceased to be a distinct actual extreme vertex, discarding at least
one slot would leave an $H$ enclosure of cost at most $C-1$, contradicting
$V(H)=C$. The limiting quadrilateral is therefore genuine and is described
by Lemma~\ref{lem:equality}.
\end{proof}

\begin{lemma}[Uniform same-$z$ representation]\label{lem:samez}
Consider any sequence of global minimizing quadrilaterals with
$\varepsilon\downarrow0$. After a subsequence and cyclic labeling, there
are a fixed orientation $R^j$, a normal chart, and a constant $M$ independent
of the sequence index with the following properties. Let
$F_\varepsilon(\theta)$ be the total $N_\varepsilon$-cost of the four
intersections in that chart, and let $F_0(\theta)$ be the corresponding
$H$-cost at the same interpolation parameters. Uniformly for $\theta$ in
a neighborhood of the limiting quadrilateral,
\begin{equation}\label{eq:uniform-cost-comparison}
 |F_\varepsilon(\theta)-F_0(\theta)|\leq M\varepsilon.
\end{equation}
For the minimizing parameters, the defect and radial projection of
Lemma~\ref{lem:growth} satisfy
\begin{equation}\label{eq:scales}
 \eta=O(\varepsilon),\qquad z-T=O(\sqrt\varepsilon),
\end{equation}
and the actual vertices have the representation
\begin{equation}\label{eq:bounded-displacement}
 P_i(\varepsilon)=R^j\bigl(P_i^z+\varepsilon D_i\bigr),
 \qquad \max_i|D_i|\leq M,
\end{equation}
where $P_i^z$ are the vertices in \eqref{eq:radial-family} with the
\emph{same} projected value $z=Q+S$. The constants in
\eqref{eq:scales} are also independent of the sequence index.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:localization} gives a limiting equality quadrilateral.
Pass to a subsequence with fixed orientation and polar-edge labels.
A supporting normal is an affine interpolation between consecutive vertices
of $K_\varepsilon^\circ$. At zero these become $H$-edge charts, possibly
with the harmless midpoint subdivision discussed above. Positive consecutive
determinants at the limit give a uniform lower denominator bound.
At identical interpolation parameters, the moving polar vertices change
normals and their intersections by $O(\varepsilon)$. On bounded sets the
gauges are uniformly Lipschitz, and \eqref{eq:gauge-comparison} gives
$N_\varepsilon-N_H=O(\varepsilon)$. This proves
\eqref{eq:uniform-cost-comparison}. It does not differentiate a maximum
and remains valid at gauge ties.

The minimizing cost is at most $C+O(\varepsilon)$ by the scaled-enclosure
bound in Lemma~\ref{lem:localization}. Consequently
Lemma~\ref{lem:growth} and \eqref{eq:uniform-cost-comparison} give
\eqref{eq:scales}. Project first by resetting crossings, then by equalizing,
keeping the resulting $z=Q+S$. The projection changes intersections by
$O(\eta)$, and moving the polar adds only $O(\varepsilon)$. This proves
\eqref{eq:bounded-displacement} with uniformly bounded scaled displacements.

One can also see denominator control directly from the radial normals in
\eqref{eq:radial-normals}. Their consecutive determinants are
$(2Q-1)/Q^2$, $(z-1)/(QS)$, $(2S-1)/S^2$, $(z-1)/(QS)$, all uniformly
positive for $Q,S\geq1$ with $z$ near $T$. Each radial side also has nonzero
horizontal span $A_z$.
\end{proof}

The retention of this \emph{same} $z$ is essential.
Replacing it by $T$ could leave an $O(\sqrt\varepsilon)$ vertex displacement,
for which a bounded first-order expansion would be false. In
\eqref{eq:bounded-displacement} that larger motion remains inside the exact,
nonnegative baseline $G(z)-C$.

\section{A uniform first-order lower certificate}
\label{sec:lower}

\begin{proposition}\label{prop:lower}
For the family \eqref{eq:octagon-family},
\[
 \liminf_{\varepsilon\downarrow0}
       \frac{V(K_\varepsilon)-C}{\varepsilon}\geq\kappa.
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:samez} to an arbitrary minimizing sequence and
work in the unrotated base coordinates of \eqref{eq:bounded-displacement}.
Write $D_i=(x_i,y_i)$ for $i=p,q,r,s$. The four contacts of the radial
reference are $v=(1,1),-e_1,-v,e_1$, with alternating barycentric weights
$\rho_z,\sigma_z$ from \eqref{eq:radial-family}. Define
\begin{equation}\label{eq:contact-rows}
 \begin{aligned}
 E_A&=\rho_z((Q-1)x_p+y_p)+\sigma_z((Q-1)x_q+y_q),\\
 E_B&=\sigma_z(-Qx_q+y_q)+\rho_z(-Qx_r+y_r),\\
 E_C&=\rho_z(-(S-1)x_r-y_r)+\sigma_z(-(S-1)x_s-y_s),\\
 E_D&=\sigma_z(Sx_s-y_s)+\rho_z(Sx_p-y_p).
 \end{aligned}
\end{equation}
For example $v=\rho_zp_z+\sigma_zq_z$, and the unnormalized normal of
that side is $(Q-1,1)$. Thus $E_A$ is its barycentric normal displacement.
The next side has normal $(-Q,1)$ and
$-e_1=\sigma_zq_z+\rho_zr_z$.

Here is the exact containment remainder. Let $X,Y$ be successive reference
vertices, let $H_0$ be their selected contact, and let the moving body point
be $H_0+\varepsilon H_1$ in base coordinates. Then
\begin{equation}\label{eq:exact-contact-remainder}
 \begin{aligned}
 &\det\bigl(Y-X+\varepsilon(D_Y-D_X),
        H_0-X+\varepsilon(H_1-D_X)\bigr)\\
 &\qquad=\varepsilon A_z(E_i-h_i)
       +\varepsilon^2\det(D_Y-D_X,H_1-D_X),
 \end{aligned}
\end{equation}
Writing $\nu_i$ for the unnormalized side normal in
\eqref{eq:contact-rows}, one has
$\det(Y-X,\xi)=-A_z(\nu_i\cdot\xi)$ for every vector $\xi$,
and $h_i=\nu_i\cdot H_1$. This produces the same factor $A_z$ on all
four sides. The baseline determinant vanishes because $H_0$ is exactly
on the radial reference side. Containment makes the left side nonnegative.
Bounded $D$, positive $A_z$, and the compact $Q,S$ neighborhood therefore
give $E_i\geq h_i-M\varepsilon$ uniformly for some $M$.
No differentiable minimizing path has been assumed.

For $j=0$ choose the physical body points
$v_\varepsilon,w_\varepsilon,-v_\varepsilon,-w_\varepsilon$ in cyclic side
order. For $j=1$ choose $e_2,-v_\varepsilon,-e_2,v_\varepsilon$;
for $j=2$ choose $-e_1,-e_2,e_1,e_2$. Pulling their velocities back by
$R^{-j}$ gives
\begin{equation}\label{eq:h-table}
 \begin{array}{c|rrrr|r}
 j&h_A&h_B&h_C&h_D&\sum h_i\\ \hline
 0&-11-9Q&40-20Q&-11-9S&40-20S&58-29z\\
 1&0&11-20Q&0&11-20S&22-20z\\
 2&0&0&0&0&0.
 \end{array}
\end{equation}
For instance $(Q-1,1)\cdot(-9,-20)=-11-9Q$, and
$(-Q,1)\cdot(20,40)=40-20Q$. Extra endpoint contacts impose further necessary
inequalities; omitting them is legitimate for the lower bound.

At the physical vertices $R^j(p,q,r,s)$ choose the gauge lower covectors
\begin{equation}\label{eq:gauge-table}
 \begin{array}{c|cccc}
 j&p&q&r&s\\ \hline
 0&n_0&(n_1+n_2)/2&-n_0&-(n_1+n_2)/2\\
 1&n_1&n_3&-n_1&-n_3\\
 2&n_2&-(n_0+n_1)/2&-n_2&(n_0+n_1)/2.
 \end{array}
\end{equation}
Each lies in the actual polar by \eqref{eq:polar} and convexity, so each
is a valid lower form at \emph{any} actual vertex. Their zeroth-order
pullbacks are always $(1,0),(-1/2,1),(-1,0),(1/2,-1)$. Their baseline sum
is $G(z)$. Put
\[
 L(D)=x_p-x_r+y_q-y_s-x_q/2+x_s/2.
\]
The polar derivatives at zero are
$n_0'=(0,9)$, $n_1'=(20,0)$, $n_2'=(20,0)$, $n_3'=0$.
Applying them to the rotated radial vertices gives
\begin{equation}\label{eq:J-functions}
 J_0(z)=9A_z,\qquad J_1(z)=20A_z,\qquad
 J_2(z)=-20A_z+\frac{29z}{2}.
\end{equation}
For example, in orientation $j=2$ the pulled-back derivative covectors are
\[
 (R^2)^Tn_2'=(0,-20),\qquad
 (R^2)^T\!\left(-\frac{n_0'+n_1'}2\right)
       =\left(-\frac92,\frac{29}2\right).
\]
The $p,r$ terms therefore contribute $-20k_z(Q+S)=-20A_z$, while the
$q,s$ terms contribute $29(Q+S)/2=29z/2$. This gives the last expression
in \eqref{eq:J-functions}.
Analytic expansion of these selected linear forms gives
\begin{equation}\label{eq:lower-expansion}
 \operatorname{cost}(P_\varepsilon)
 \geq G(z)+\varepsilon\{J_j(z)+L(D)\}-O(\varepsilon^2),
\end{equation}
uniformly for bounded $D$. It is unnecessary for a selected form to maximize
at a perturbed vertex. In particular the polar midpoint $n_3$ is essential
in row $1$ of \eqref{eq:gauge-table}, despite its separation from all limiting
\emph{side normals}. This avoids an invalid interchange of a maximum and a
derivative.

The dual identity follows by summing \eqref{eq:contact-rows}. With
$X=x_p-x_r$ and $Y=y_q-y_s-x_q/2+x_s/2$,
\begin{equation}\label{eq:dual-sum}
 \sum E_i=\frac{(z-1)^2}{z}X+\frac2zY.
\end{equation}
At $z=T$, multiplication by $B=T/2$ gives exactly $L(D)=X+Y$.
The off-$z$ residual factors as
\begin{equation}\label{eq:dual-residual}
 \frac{B(z-1)^2}{z}-1
   =\frac{B(z-T)(z-1/T)}z,\qquad
 \frac{2B}{z}-1=-\frac{z-T}{z}.
\end{equation}
Consequently, boundedness of $D$, \eqref{eq:scales}, and the nonnegative
multiplier $B$ yield
\[
 L(D)\geq B\sum h_i-O(\sqrt\varepsilon).
\]
All coefficient functions in \eqref{eq:h-table} and
\eqref{eq:J-functions} are smooth in $z$ near $T$. Their limiting combined
values are
\begin{align*}
 9A+B(58-29T)&=\kappa,\\
 20A+B(22-20T)&=T,\\
 -20A+29T/2&=\kappa.
\end{align*}
Their minimum is $\kappa>0$. Inserting this into
\eqref{eq:lower-expansion} gives, along the arbitrary minimizing subsequence,
\[
 \operatorname{cost}(P_\varepsilon)
 \geq G(z)+\kappa\varepsilon-O(\varepsilon^{3/2})
 \geq C+\kappa\varepsilon-O(\varepsilon^{3/2}).
\]
The potentially larger radial drift is inside the exact nonnegative
$G(z)-C$; its effect on the certificate is only
$O(\varepsilon|z-T|)=O(\varepsilon^{3/2})$.

If the full lower limit were smaller than $\kappa$, choose a violating
parameter sequence and global minimizers. Lemma~\ref{lem:localization} gives
a subsequence in one of the finite charts just analyzed, contradicting its
lower bound. The estimate therefore concerns the unrestricted minimum,
including changing contacts and endpoint approaches, not a selected optimizer
path.
\end{proof}

\section{A centered upper enclosure with matching slope}
\label{sec:upper}

\begin{proposition}\label{prop:upper}
There are centered quadrilateral enclosures of $K_\varepsilon$, for all
sufficiently small positive $\varepsilon$, with cost
$C+\kappa\varepsilon+O(\varepsilon^2)$.
\end{proposition}

\begin{proof}
To distinguish these coordinates from the radial parameters above, put
\[
 X=B(1-9\varepsilon),\quad Y=B(1-20\varepsilon),\quad Z=X+Y-1,
\]
and define
\begin{equation}\label{eq:upper-vertices}
 u=(X,Y),\qquad
 q=\left(\frac{X(X-Y-1)}Z,\frac{Y(X-Y+1)}Z\right).
\end{equation}
The two strip forms are
\[
 a=\left(\frac{1-Y}X,1\right),\qquad
 b=\left(-1,\frac{X-1}Y\right).
\]
They satisfy $a\cdot u=1$, $b\cdot u=-1$, and
$a\cdot q=b\cdot q=1$. At zero they are independent, and remain so for
small positive parameters. Their absolute strip intersection is therefore
the quadrilateral $\conv\{\pm u,\pm q\}$.

The axis generators satisfy both absolute strip inequalities. Since
$u=Bv_\varepsilon$, the two forms take absolute value $1/B<1$ on
$v_\varepsilon$. At $w_\varepsilon$ the $a$ inequality is strict already
at zero, while
\[
 b\cdot w_\varepsilon
 =1+20\varepsilon\left(2\frac{X-1}Y-1\right)<1
\]
for sufficiently small positive parameters, because $(B-1)/B<1/2$.
The opposite inequality follows by continuity; central symmetry gives the
remaining body generators. Hence this is an actual enclosure.

The $u$ gauge is exactly $B$. At zero, $q=(-A/2,A/2)$ has unique maximizing
polar vertex $(-1,1)$. That strict branch persists as $n_2$ for small positive
$\varepsilon$. With $h=(1-40\varepsilon)/(1-20\varepsilon)$, the exact cost is
\begin{equation}\label{eq:upper-cost}
 U(\varepsilon)=2B+
 2\frac{hX+Y+(X-Y)(Y-hX)}{Z}.
\end{equation}
At zero $Z=\sqrt2$ and its derivative is $-29B$. The numerator in the fraction
has value $2B$ and derivative $-49B$. Thus
\[
 U(0)=C,\qquad U'(0)=-49\sqrt2 B+58B^2
      =B(29-20\sqrt2)=\kappa.
\]
Analyticity gives the claimed expansion.
\end{proof}

Combining Proposition~\ref{prop:lower}, Proposition~\ref{prop:upper}, and
$V\leq W\leq U$ proves Theorem~\ref{thm:main}. The argument establishes both
first-order asymptotics without deciding exact equality of the two indices
at a fixed positive parameter or supplying an effective cutoff.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The expansions for $V$ and $W$ do not assert exact equality at a fixed
positive parameter. They give sufficiently small rational octagons above
the hexagonal value, without an effective cutoff. The unrestricted value
at $\varepsilon=1/500$, corresponding after scaling to
\cite{BarritzOctagonW}, remains unresolved. An explicit certified parameter,
higher-order behavior and the global planar maximum are further questions.
The sufficiently-small-parameter conclusion is analytic.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
v2.6 Accepted~\cite{AIMR}. The theorem and new lemmas have candidate status,
supported by the written proof, adversarial AI component review and exact
algebra. The imported hexagon results retain their candidate status.
The Public Research Assurance Record maps premises to evidence and remaining
verification limits. Independent verification for established status is
incomplete; no formalized proof is supplied. The protocol is not external
accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with mathematics, programming and exposition.
ChatGPT (OpenAI) reviewed the research proof and independently implemented
exact checks; Claude (Anthropic) reviewed the complete manuscript and
reconstructed its proof. Robert Barritz directed the work and commissioned
reviews, retaining release and correction responsibility. No qualified human
mathematical examination is documented. A fresh-visible-context AI exposition audit reconstructed the reviewed
article; the support records its scope and the checked clarification successor.

\paragraph{Tool and Computational Resource Disclosure.}
Floating-point searches guided discovery and are not proof premises.
Supporting checks use rational and $\Q(\sqrt2)$ arithmetic, polynomial
identities and interval sign certificates. Replay requires Python's standard
library, without a solver, accelerator, network or external AI service.
These checks do not replace the analytic completeness and uniformity arguments;
the report records their actual versions and scope.

\paragraph{Reproducibility and supporting material.}
The proof sources, exact checks, dependencies and actual review are supplied in
\begin{quote}\footnotesize
Archive: \nolinkurl{PLANAR_UNRESTRICTED_OCTAGON_SUPPORT_V1_20261031.zip}\\
Report: \nolinkurl{report/PLANAR_UNRESTRICTED_OCTAGON_VERIFICATION_REPORT_V1_20261031.pdf}.
\end{quote}
The archive's \texttt{README.txt} gives integrity and replay routes. Its
Public Research Assurance Record distinguishes proof, finite controls,
computation and AI assessment; successful hashes or executions do not certify
the theorem.

\paragraph{Reuse and corrections.}
Original text, code and data are offered under CC0 1.0 Universal; cited works
and software retain their own rights. Correction reports may be submitted at
\url{https://tally.so/r/XxVr7O}, identifying the edition and statement.
Released editions will be preserved, with substantive corrections linked
under the response process in the support.

\end{document}